\documentclass[12pt,reqno,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=5.55in,textheight=8.08in,centering,headheight=15pt,headsep=19pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{17,62,93}
\definecolor{jade}{RGB}{8,87,76}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=jade,urlcolor=jade,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Integral equivalence, nonisomorphic stabilizers and sharp finite étale rigidity},pdfauthor={},pdfsubject={Finite permutation groups and arithmetic geometry},pdfkeywords={Permutation lattices, Burnside ring, finite étale schemes, Grothendieck ring}}
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{rem}[thm]{Remark}
\newtheorem{ex}[thm]{Example}

\newtheoremstyle{main}{9pt}{9pt}{\itshape}{}{\bfseries}{.}{.5em}{}
\theoremstyle{main}
\newtheorem{main}{Theorem}

\numberwithin{equation}{section}
\newcommand{\A}{\mathbb A}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Lef}{\mathbb L}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\OO}{\mathcal O}
\newcommand{\Sm}{\mathfrak S}
\newcommand{\Alt}{\mathfrak A}
\newcommand{\triv}{\mathbf 1}
\newcommand{\mk}[1]{m_{#1}}
\newcommand{\orb}{\backslash}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\res}{\operatorname{Res}}
\newcommand{\ind}{\operatorname{Ind}}
\newcommand{\gal}{\operatorname{Gal}}
\newcommand{\spec}{\operatorname{Spec}}
\newcommand{\sym}{\operatorname{Sym}}
\newcommand{\PSL}{\operatorname{PSL}}
\newcommand{\Stk}{\mathrm{Stck}}
\newcommand{\Var}{\mathrm{Var}}
\newcommand{\bZ}{\overline{\zeta}}
\newcommand{\z}{\zeta}
\newcommand{\e}{\varepsilon}
\newcommand{\pp}{\mathfrak p}
\newcommand{\incl}{\hookrightarrow}
\newcommand{\iso}{\simeq}
\allowdisplaybreaks[2]
\title[Integral equivalence and finite \'etale rigidity]{Integral equivalence, nonisomorphic stabilizers and sharp finite \'etale rigidity}
\date{}
\begin{document}
\begin{abstract}
The smallest degree of two nonisomorphic finite group actions with
isomorphic integral permutation lattices is \(24\). The same minimum
holds for isomorphism of the permutation modules over every prime field. At equality we identify the
restriction to each minimal subgroup detecting the difference. We
construct an integral intertwiner for Webster's degree-\(24\) example
and factor the resulting relation between classes of tori. In
characteristic zero, equality of finite \'etale classes in the stack
ring or dimension completion forces isomorphism through degree \(23\).
The bound is sharp over \(\Q\), even with local isomorphism everywhere.
Over any number field the places of local failure in degree \(24\)
can be prescribed as any finite set of finite places whose residue
cardinalities are not congruent to one modulo three. This condition
is necessary.

For transitive actions we construct arbitrarily large families of
pairwise nonisomorphic core-free stabilizers satisfying both integral
and solvable equivalence. We also construct integrally equivalent
families in solvable groups. These answer questions of Prasad and
Sutherland. Both constructions work over every number field and give families
of extensions in a common Galois closure.
\end{abstract}
\maketitle

\section{Introduction}

A permutation basis of a lattice remembers an action on a finite set.
How much can one recover after forgetting that basis? If the action is
transitive, the problem asks what the lattice determines about a point
stabilizer. For an arbitrary action one can ask for the first degree at
which recovery fails. These questions have different answers, with
consequences for number fields in the first case and for finite
\'etale algebras in the second.

Throughout, \(G\) is a finite group, sets are finite left sets, and
\(\Z[X]\) is the free abelian group with basis \(X\) and its induced
\(G\)-action. We call \(X,Y\) \emph{integrally equivalent} if
\(\Z[X]\iso\Z[Y]\) as \(G\)-lattices, and \emph{solvably equivalent}
if their restrictions are isomorphic as sets for every solvable
subgroup of \(G\). Subgroups are compared via their coset spaces.
A subgroup is core-free if its coset action is faithful.

\subsection{The smallest degree}
The rational version of linear equivalence goes back to Gassmann
\cite{Gassmann}. The regular set of the Klein four-group with two
fixed points added and the union of its three two-point orbits
give the familiar degree-six example. A modular test at \(2\)
already separates this pair. Webster \cite{Webster} studied small
linearly equivalent sets and exhibited two actions of the dihedral
group of order \(12\) on \(24\) points which are linearly equivalent
over every field. We prove that these actions are extremal and that
one integral map suffices.

\begin{main}\label{ma:size}
The least common size of two nonisomorphic \(G\)-sets \(X,Y\), allowing
\(G\) to vary, is \(24\) under either of the following requirements.
\begin{enumerate}
\item \(\Z[X]\iso\Z[Y]\) as \(\Z[G]\)-modules.
\item \(\F_p[X]\iso\F_p[Y]\) as \(\F_p[G]\)-modules for every prime \(p\).
\end{enumerate}
In degree \(24\) under the second requirement, pass to the faithful
action on \(X\sqcup Y\). Every subgroup \(H\) minimal under inclusion
with \(|X^H|\ne|Y^H|\) is isomorphic to \(\Sm_3\times C_2\). Up to
exchange and isomorphism, the two restrictions are Webster's pair.
Their respective orbit sizes are
\[
 (12,3,3,2,2,2),\qquad (6,6,6,4,1,1).
\]
\end{main}

The uniqueness assertion concerns restrictions. A larger group
can have several subgroups of interest. We do not assume the actions
are transitive. For comparison, Sutherland \cite[\S4.3]{Suth}
reports the minimum \(32\) in the transitive locally integral
problem, using a classification of small transitive groups.
Our argument for arbitrary actions uses subgroup lattices and
elementary index bounds, with no list of transitive or simple groups.

\subsection{The geometric threshold}
Let \(k\) have characteristic zero. Write
\[
 R=K_0(\Var_k),\quad \Lef=[\A^1_k],\quad
 M=R[\Lef^{-1}],\quad S=K_0(\Stk_k).
\]
Here \(S\) uses finite type algebraic stacks with affine stabilizers.
Put a hat over \(M\) for its dimension completion. A finite \'etale
scheme has degree equal to its number of geometric points.

\begin{main}\label{ma:geometry}
Let \(V,W\) be finite \'etale \(k\)-schemes. If \(\deg V\le23\) and
\([V]=[W]\) in any one of
\begin{equation}\label{eq:targets}
 S,\quad \widehat M,\quad
 S\otimes\Q,\quad \widehat M\otimes\Q,\quad
 \widehat{M\otimes\Q},\quad
 R\otimes_{\Z[t]}\Q(t),\qquad t\mapsto\Lef,
\end{equation}
then \(V\iso W\). The same implication holds for equality in \(M\).
Over \(\Q\) there are infinitely many pairs of nonisomorphic degree-\(24\)
schemes with equality in all six targets of \eqref{eq:targets} and
isomorphism at every completion. There are also such equalities in
degree \(24\) with failure of isomorphism over \(\Q_3\).
\end{main}

Equality in \(M\) means \(\Lef\)-equivalence. Lin, Shinder and
Zimmermann \cite[Corollary 2.13]{LSZ} proved, among other cases,
rigidity through degree five for arbitrary finite \'etale schemes,
and through six for irreducible ones. The modular realization used
here distinguishes actions even when their rational characters agree.
More precisely, Theorems~\ref{th:places} and~\ref{th:generalplaces}
characterize the finite sets of places where degree-\(24\) examples
can fail local isomorphism. At an exceptional place the decomposition
group must contain \(\Sm_3\times C_2\). The commutator subgroup of its
\(\Sm_3\) subgroup gives a restriction on tame inertia, and local
cubic extensions show that this restriction suffices. The sharpness examples concern the six displayed targets. We leave
open whether they are \(\Lef\)-equivalent.

In fact, for the examples we prove an identity in \(R\) itself.
With \(\Delta=[W]-[V]\) one has
\begin{equation}\label{eq:annintro}
 \Lef(\Lef^6-1)(\Lef^4-1)(\Lef^3-1)^2
 (\Lef^2-1)^2(\Lef-1)^2\,\Delta=0 .
\end{equation}
The factorization comes from the two orbit partitions in
Theorem~\ref{ma:size}. The disjoint union of the connected
components, including multiplicities, matters here. Neither side
of the example is a number field.

\subsection{The stabilizer problem}
Prasad \cite[Question 1]{Prasad} asked whether integral equivalence
forces abstract isomorphism of subgroups, or conjugacy in some common
finite overgroup. Sutherland \cite[Questions 3.6 and 4.1]{Suth} asked
whether integral equivalence can fail to imply solvable equivalence,
and whether solvably equivalent subgroups must be isomorphic.
The following statement gives families for all three questions.

\begin{main}\label{ma:stab}
For every \(r\ge2\) there are \(r\) pairwise nonisomorphic core-free
subgroups of equal index in a finite group, with integrally equivalent
coset actions. One can require either of the following additional
properties.
\begin{enumerate}
\item The ambient group is solvable, of derived length at most five.
No two of the actions are solvably equivalent.
\item The actions are all solvably equivalent. The ambient group
can be taken to be symmetric.
\end{enumerate}
In both cases one can realize the ambient group as the Galois group
of a common normal closure over \(\Q\) with the \(r\) fixed fields
pairwise nonisomorphic and everywhere locally isomorphic.
\end{main}

The solvable construction uses a group-ring unit of Hertweck
\cite{Hertweck,Baechle}. The simultaneous construction starts with Scott's integral
equivalence \cite{Scott}. The new step common to both is to encode
fixed points by normal subgroups of prime order inside the stabilizers.
It separates their abstract isomorphism types, and the distinction
survives induction to a faithful action. We also give a proof of the
solvable-equivalence counterexample alone that uses neither of those
inputs.

Theorem~\ref{th:families} gives infinitely many linearly disjoint
realizations over every number field.
The role of decomposition groups deserves emphasis. An integral
comparison can fail a solvable restriction test, yet pass every test
arising at a place of a particular number field realization.
Theorem~\ref{ma:stab} does not decide whether integrally equivalent
number fields must be locally isomorphic.

\subsection{Structure of the arguments}
Section~\ref{sec:marks} describes the restriction tests. Sections
\ref{sec:reduction}--\ref{sec:nonsol} bound the degree by counting
points with prescribed stabilizer. Sections~\ref{sec:pair}
and~\ref{sec:lift} identify the equality case and give an integral
isomorphism. Sections~\ref{sec:cohom}--\ref{sec:local} prove
Theorem~\ref{ma:geometry}. The last three sections treat the
transitive problem. They can be read directly after
Section~\ref{sec:marks}.

\section{Marks, restrictions and modular tests}\label{sec:marks}

Write \(B(G)\) for the Burnside ring with addition induced by disjoint
union and multiplication by Cartesian product. Its underlying group
is free on \([G/U]\) for \(U\) running through representatives of
the conjugacy classes of subgroups. The \emph{mark} \(\mk H(X)\)
is \(|X^H|\). We use the same symbol for the corresponding ring
map \(B(G)\to\Z\). General background on the Burnside ring and its
rational idempotents can be found in \cite{Bouc,Gluck}.

\begin{lem}\label{lem:table}
The full collection of marks is injective on \(B(G)\). For a family
of subgroups closed under passage to subgroups, equality of marks on
the family is equivalent to isomorphism of the two restricted sets
at each member.
\end{lem}
\begin{proof}
A point \(gU\) of \(G/U\) is fixed by \(H\) exactly when
\(g^{-1}Hg\le U\). Thus the table with rows and columns ordered by
decreasing subgroup order is triangular, with diagonal
\([N_G(H):H]\ne0\). The injectivity follows over \(\Z\).
Within a subgroup \(D\) all marks of the restricted actions are
computed at subgroups of \(D\), giving the second assertion.
\end{proof}

A group is \(p\)-\emph{hypoelementary} if it has a normal \(p\)-subgroup
\(P\) and cyclic quotient of order prime to \(p\). We allow \(P=1\).
If the quotient is cyclic of arbitrary order, taking the inverse
image of its Sylow \(p\)-subgroup gives the stated form. We say
\emph{hypoelementary} when the prime is allowed to vary. Subgroups
and quotients inherit the property for the same prime. In particular
cyclic groups and prime-power groups are included.

\begin{prop}[Modular criterion]\label{pr:conlon}
For \(G\)-sets \(X,Y\) and a prime \(p\) the following are equivalent.
\begin{enumerate}
\item The permutation modules over \(\F_p\) are isomorphic.
\item The marks agree at every \(p\)-hypoelementary subgroup.
\item The permutation lattices over \(\Z_p\) are isomorphic.
\end{enumerate}
\end{prop}

\begin{proof}
This is the permutation-module form of Conlon's criterion \cite{Conlon}, discussed
in \cite[Theorem 2.4]{Bartel}. We recall the mechanism since we need
integer fixed point counts even when those counts are divisible by
\(p\). For \(P\) a \(p\)-subgroup and \(M\) an \(\F_p[G]\)-module,
form the Brauer quotient
\[
 M(P)=M^P\Big/\sum_{D<P}\operatorname{Tr}_D^P(M^D),\qquad
 \operatorname{Tr}_D^P(v)=\sum_{gD\in P/D}gv .
\]
It is a module for \(N_G(P)/P\). For \(M=\F_p[X]\) a basis of
\(M^P\) consists of the orbit sums. Each sum on an orbit of size
greater than one is a transfer from a point stabilizer. A transfer
from a proper subgroup has coefficient zero at every fixed point,
because the index is divisible by \(p\). Consequently
\[
 \F_p[X](P)=\F_p[X^P]
\]
canonically as a permutation module.

If \(s\in N_G(P)/P\) has order prime to \(p\), take its Brauer trace
on this quotient. On each cycle of length \(a\) the eigenvalues
are all the \(a\)-th roots of unity. After lifting them to
characteristic zero the sum is zero unless \(a=1\), in which
case it is one. Thus this trace is exactly \(\mk H(X)\), where
\(H\) is the inverse image of \(\langle s\rangle\) in \(N_G(P)\).
All the desired subgroups arise this way. This proves the implication
from (1) to (2).

For the converse, over a sufficiently large finite extension \(E\)
of \(\F_p\), these traces separate the classes of \(p\)-permutation
modules in the split representation ring after scalar extension
of that ring to a suitable characteristic-zero field
\cite[Proposition 2.18]{BT}. The split group is free abelian on
indecomposables by Krull--Schmidt, so equality there gives
\(E[X]\iso E[Y]\). Restriction of scalars gives an isomorphism of
\([E: \F_p]\) copies on each side. Krull--Schmidt again cancels
this multiplicity.

Finally, a matrix defining a map from one permutation module to
another is equivariant precisely when its entries are constant on
the diagonal orbits of pairs of basis elements. Lift one entry per
orbit from \(\F_p\) to \(\Z_p\). An invertible matrix then has
unit determinant over \(\Z_p\). Reduction proves the reverse
implication.
\end{proof}

We call condition (1) for all primes \emph{local integral equivalence}.
It implies equality of all cyclic marks, hence equality of rational
permutation characters. The rational representations are isomorphic
by ordinary character theory \cite{SerreRep}. Conversely, equal
rational characters give equal cyclic marks, by evaluation at a
generator. In particular local integral equivalence is equivalent
to linear equivalence over every field, using extension of scalars
from the prime field in each characteristic.

\begin{rem}\label{re:kernel}
The kernel of the action on \(X\) is the kernel on the corresponding
permutation module over any field. Distinct basis elements remain
distinct even in characteristic two. Thus locally integrally
equivalent sets have the same action kernel. Passing to the quotient
keeps the module isomorphisms, since linear maps commuting with the
group commute with its image. We may therefore apply the same
criterion in the faithful quotient without supposing that preimages
of hypoelementary groups are hypoelementary.
\end{rem}

\section{A discrepancy at a single subgroup}\label{sec:reduction}

Let \(X_0,Y_0\) be nonisomorphic locally integrally equivalent
\(G\)-sets of common size \(n\). Choose \(H\le G\) minimal under
inclusion among the subgroups with unequal marks. Such subgroups
exist by Lemma~\ref{lem:table}. Every proper subgroup of \(H\)
sees isomorphic sets. By Proposition~\ref{pr:conlon}, \(H\) is
not hypoelementary.

Choose a normal subgroup \(N\) of \(H\) such that \(Q=H/N\)
has smallest order among the nonhypoelementary quotients of \(H\).
In particular all proper quotients of \(Q\) are hypoelementary.
The \(Q\)-sets obtained by taking \(N\)-fixed points have equal
sizes, since \(N<H\), and their \(U/N\)-marks for \(N\le U\le H\)
are the original \(U\)-marks. Their only difference in marks is
therefore at \(Q\).

Cancel the common transitive summands of these \(Q\)-sets with
multiplicity. Denote the results by \(X,Y\) and interchange them
if necessary so that
\begin{equation}\label{eq:reduced}
 \begin{gathered}|X|=|Y|=d\le n,\qquad
 \mk Q(X)-\mk Q(Y)=m>0,\\
 \mk U(X)=\mk U(Y)\ \text{for }U<Q .\end{gathered}
\end{equation}
Then \(X\) has \(m\) singleton orbits and \(Y\) has none. The
two sets have the same number of orbits, by averaging the fixed
point counts of individual elements of the noncyclic group \(Q\).

For subgroups \(U\le B\), let \(\mu(U,B)\) be the M\"obius function
of the subgroup lattice. We sum over actual subgroups, including
every conjugate, and write
\[
 T(B)=\sum_{U\le B}|\mu(U,B)|,\qquad
 a(B)=\#\{M\le B:M\text{ is maximal proper}\}.
\]
In particular, if \(B\ne1\), then
\begin{equation}\label{eq:Tlower}
 T(B)\ge2a(B).
\end{equation}
Indeed \(\sum_{U\le B}\mu(U,B)=0\), and each maximal subgroup
contributes \(-1\).

\begin{lem}\label{le:count}
In the reduced situation \eqref{eq:reduced} one has
\[
 2d=mT(Q),\qquad d\ge m a(Q).
\]
For each maximal subgroup \(M\) of \(Q\), there are exactly \(m\)
points on \(Y\) with stabilizer \(M\), and \([N_Q(M):M]\mid m\).
An orbit of type \(Q/I\) occurs in \(X\) precisely when
\(\mu(I,Q)>0\).
\end{lem}
\begin{proof}
Denote the difference in the numbers of points with stabilizer
exactly \(I\) by \(b_I\). A point is fixed by \(U\) exactly when
its stabilizer contains \(U\), whence
\[
 \sum_{I\ge U}b_I=m\,\triv_{U=Q},\qquad b_U=m\mu(U,Q).
\]
For each \(U\), points with stabilizer \(U\) occur on at most
one side, because any such orbit is isomorphic to \(Q/U\).
Summing \(|b_U|\) therefore counts the points on both sides.
For \(M\) maximal the sign is negative and each copy of \(Q/M\)
accounts for \([N_Q(M):M]\) points whose stabilizer is \(M\).
This also proves the divisibility and the lower bound for \(d\).
\end{proof}

The lemma can be viewed as an integral size formula for multiples
of the top rational Burnside idempotent. In particular, choosing
the smallest possible quotient above is useful even if a great
many points are lost. If the initial degree is the smallest possible,
the lower bound will force every point to survive.

\section{Solvable quotients and their equality case}\label{sec:sol}

We now assume that \(Q\) in \eqref{eq:reduced} is solvable. It has
a normal maximal subgroup, by taking a prime-order quotient of its
nontrivial abelianization. Lemma~\ref{le:count} gives \(m\ge2\),
so \(d\ge T(Q)\).

\begin{lem}\label{le:frattini}
The Frattini subgroup \(\Phi(Q)\) is trivial.
\end{lem}
\begin{proof}
We show that hypoelementarity lifts from the Frattini quotient of
any finite group \(B\). Suppose \(D/\Phi(B)\) is a normal Sylow
\(p\)-subgroup of \(B/\Phi(B)\) with cyclic quotient, and take
\(P\) a Sylow \(p\)-subgroup of \(D\). Then \(D=P\Phi(B)\).
Conjugacy of Sylow subgroups in \(D\) gives the Frattini argument
\[
 B=D N_B(P)=\Phi(B)N_B(P).
\]
A proper subgroup lies in a maximal subgroup and hence cannot
generate \(B\) together with \(\Phi(B)\). Thus \(P\) is normal
in \(B\). A lift of a generator of \(B/D\), together with \(P\),
also generates \(B\) modulo \(\Phi(B)\) and hence generates \(B\).
This gives a cyclic quotient by \(P\). If \(\Phi(Q)\ne1\),
minimality of \(Q\) would give just this situation, a contradiction.
\end{proof}

A nilpotent \(Q\) must have at least two noncyclic Sylow subgroups.
With at most one, the product of all remaining Sylow subgroups
would be cyclic. A noncyclic \(p\)-group has at least \(p+1\)
maximal subgroups by the hyperplanes of its elementary abelian
Frattini quotient. For groups of coprime orders every subgroup
of the product splits as a product, as seen by taking powers of
each element isolating one coordinate. The M\"obius function
on the product lattice multiplies, by the defining inversion
identity. It follows from \eqref{eq:Tlower} that in the nilpotent
case
\[
 T(Q)\ge 2(2+1)\cdot2(3+1)=48 .
\]

Assume henceforth in this section that \(Q\) is nonnilpotent.
Let \(A\) be a minimal nontrivial normal subgroup. Solvability
makes \(A\) elementary abelian. By Lemma~\ref{le:frattini} there
is a maximal subgroup \(C\) missing \(A\), meaning \(A\not\le C\).
We have \(Q=AC\), and \(A\cap C\) is normalized by \(C\) and
centralized by \(A\), so is trivial by minimality. This gives a
complement to \(A\).

\begin{lem}\label{le:complements}
If \(c\) denotes the number of complements to \(A\), then
\[
 T(Q)=(1+c)T(Q/A).
\]
\end{lem}
\begin{proof}
We give the relevant form of the complement argument for
M\"obius functions \cite{Crapo}. For \(U\ge A\) the interval
above \(U\) identifies with the interval above \(U/A\). For
\(U\not\ge A\) one has
\begin{equation}\label{eq:mobcomp}
 \mu(U,Q)=-\sum_{\substack{C\text{ complement to }A\\ U\le C}}\mu(U,C).
\end{equation}
To check the recursion, sum the proposed values over all
overgroups of such a \(U\). The terms from overgroups containing
\(A\) sum to \(\triv_{UA=Q}\). Those in \eqref{eq:mobcomp}
give
\[
 -\sum_{C\ge U,\ C\text{ complement}}\ 
       \sum_{U\le V\le C}\mu(V,C)
 =-\triv_{U\text{ a complement}} .
\]
The indicators agree, since \(UA=Q\) implies \(U\cap A\)
normal in \(Q\) and \(A\not\le U\). This proves the formula.
For fixed \(U\) all the summands on its right have the same
value \(\mu(UA/A,Q/A)\) via projection \(C\iso Q/A\).
Taking absolute values thus causes no cancellation. Each complement
contributes \(T(Q/A)\) to the sum over subgroups missing \(A\).
The remaining subgroups supply one more copy.
\end{proof}

\begin{prop}\label{pr:sol}
If \(Q\) is solvable then \(d\ge24\). Equality implies \(m=2\)
and \(Q\iso\Sm_3\times C_2\).
\end{prop}
\begin{proof}
We record two elementary bounds. A noncyclic finite group is
covered by its maximal subgroups. Two proper subgroups cannot
cover a group, so at least three are required. A nonnilpotent
solvable group has at least four maximal subgroups. Indeed it has
a normal maximal subgroup and a nonnormal maximal subgroup, by
the maximal-subgroup criterion for nilpotence \cite{Isaacs}.
The nonnormal one is self-normalizing and has at least three
conjugates.

First suppose that \(A\) is noncentral. Then \(A\cap Z(Q)=1\).
An element in \(A\) normalizing a complement \(C\) centralizes
\(C\), since the commutators lie in \(A\cap C\), and hence
centralizes \(Q\). Therefore \(A\) produces \(|A|\) different
complements by conjugation. We have \(|A|\ge3\) because a
normal subgroup of order two is central. Also \(Q/A\) is
noncyclic, for otherwise \(Q\) is hypoelementary. Consequently
\[
 d\ge T(Q)=(1+c)T(Q/A)\ge(1+3)\cdot6=24 .
\]
If equality holds, \(m=2\), \(|A|=3\), and a complement \(B\)
has \(T(B)=6\). It is noncyclic and has exactly three maximal
subgroups, hence is nilpotent. A noncyclic Sylow subgroup already
accounts for at least three maximal subgroups, and each additional
prime divisor accounts for another. It follows that \(B\) is
a \(2\)-group with \(B/\Phi(B)\iso C_2^2\).

The action on \(A\) gives a surjection \(B\to C_2\) with
\(\Phi(B)\) in its kernel. Thus \(\Phi(B)\) centralizes \(A\)
and is normal in \(Q\). We obtain
\[
 Q/\Phi(B)\iso C_3\rtimes C_2^2\iso\Sm_3\times C_2 ,
\]
where one involution inverts \(C_3\) and a second centralizes it.
This group has nonnormal Sylow \(2\)-subgroups and noncyclic
quotient by its normal Sylow \(3\)-subgroup. It is not
hypoelementary. Minimality of \(Q\) gives \(\Phi(B)=1\).

Now suppose \(A\) is central, so \(Q=C_q\times B\) for a prime
\(q\). The proper quotient \(B\) is hypoelementary and
nonnilpotent. Let \(P\) be a normal Sylow \(p\)-subgroup of
\(B\) with cyclic quotient. Necessarily \(p\ne q\), as otherwise
\(P\times C_q\) would suffice for \(Q\). Also \(q\mid |B/P|\),
since otherwise \(C_q\times B/P\) is cyclic. There are \(q\)
homomorphisms \(B/P\to C_q\), giving \(q\) distinct complements
as graphs. By the second elementary bound,
\[
 d\ge T(Q)\ge(1+q)T(B)\ge 3\cdot8=24 .
\]
At equality \(m=2\), \(q=2\), and \(B\) has exactly four maximal
subgroups. One is normal and the others form a single class of
index three. The coset action for a nonnormal maximal subgroup has
image \(\Sm_3\), since the transitive image cannot be cyclic.
Its kernel is the intersection of the three conjugate subgroups
and lies also in the normal maximal subgroup, the inverse image
of \(\Alt_3\). Thus the kernel is \(\Phi(B)\). Once again the
quotient of \(Q\) by \(\Phi(B)\) is \(\Sm_3\times C_2\), and
minimality finishes the proof.
\end{proof}

\section{Excluding nonsolvable quotients}\label{sec:nonsol}

We retain the minimal quotient \(Q\) and the disjoint orbit
supports in \eqref{eq:reduced}. The following bound includes the
endpoint, where simple counting of maximal subgroups would leave
an ambiguity.

\begin{prop}\label{pr:nonsol}
If \(Q\) is nonsolvable then \(d>24\).
\end{prop}
\begin{proof}
Suppose \(d\le24\). Every nontrivial proper quotient of \(Q\) is
solvable. Thus every minimal nontrivial normal subgroup \(A\)
of \(Q\) is nonsolvable. Two distinct such subgroups have trivial
intersection, which would embed \(Q\) in a product of solvable
groups. So \(A\) is unique, allowing \(A=Q\).

\smallskip
\noindent\emph{Maximal subgroups missing \(A\).}
Each maximal subgroup \(M\) missing \(A\) is core-free, since any
nontrivial normal subgroup contains \(A\). Its coset action embeds
\(Q\) into \(\Sm_{[Q:M]}\), so \([Q:M]\ge5\). The subgroup
\(M\) is nonnormal and has \([Q:M]\) conjugates. Its index divides
\(|A|\), as \(Q=AM\).

For each prime \(p\mid |A|\), take \(P\) a Sylow \(p\)-subgroup
of \(A\). It cannot be normal in \(Q\), by minimality and
nonsolvability of \(A\). The Frattini argument gives
\(A N_Q(P)=Q\). A maximal subgroup containing \(N_Q(P)\)
therefore misses \(A\) and has index dividing \([A:P]\), prime
to \(p\). The indices of the maximal subgroups missing \(A\)
cannot have a common prime divisor. Thus at least two conjugacy
classes occur, and they contribute at least \(5+6=11\) actual
subgroups in total.

\smallskip
\noindent\emph{An observation about the positive side.}
If \(Q/I\) occurs on \(X\) and \(I<Q\), then \(\mu(I,Q)>0\).
In particular \(I\) is nonmaximal and lies in at least two
distinct maximal subgroups. In fact if a unique maximal subgroup
\(M\) contains \(I\), the two M\"obius values at \(Q,M\)
cancel. Descending in the interval shows that each value
at \(I\le U<M\) vanishes.

\smallskip
\noindent\emph{The nonperfect case.}
If \(Q\) has nontrivial abelianization, a further normal maximal
subgroup forces \(m\ge2\), so
\[
 24\ge d\ge m a(Q)\ge 2(11+1)=24 .
\]
All inequalities are equalities. There is a unique normal maximal
subgroup, of index two by the divisibility in
Lemma~\ref{le:count}. The remaining maximal subgroups occur in
classes of sizes five and six. The counts in that lemma exhaust
\(Y\), with orbit sizes \(2,5,5,6,6\). Hence \(X\) also has
five orbits, two singletons and three more. Each of the latter
has stabilizer strictly contained in two distinct maximal subgroups,
at least one of index at least five. Each orbit thus has at least
ten points, which is impossible.

\smallskip
\noindent\emph{The perfect case.}
If \(Q\) is perfect it is nonabelian simple, since a perfect
solvable quotient is trivial. Write \(a\ge5\) for the minimum
index of a proper subgroup. We claim that every nonsingleton
orbit on \(X\) has size at least \(3a\). Otherwise its stabilizer
\(I\) has index two in each of its maximal overgroups, since
\([Q:I]<3a\). Two distinct maximal overgroups then normalize
\(I\) and generate \(Q\). Simplicity gives \(I=1\), in which
case every maximal subgroup has order two. Every cyclic subgroup
is proper and lies in a maximal subgroup. This makes \(Q\) a
group of exponent two, a contradiction.

Each conjugacy class of maximal subgroups gives \(m\) orbits of
\(Y\), by self-normalization. Thus \(Y\) has at least \(2m\)
orbits, and \(X\) has at least \(m\) nonsingleton orbits.
Two would require at least \(1+6a>24\) points. Therefore \(m=1\),
\(X\) consists of a singleton and one more orbit, and \(Y\)
consists of exactly two maximal-subgroup orbits. Write their
sizes as \(a\le b\), since a minimum-index proper subgroup is
maximal. The nonsingleton orbit on \(X\) has size \(z=a+b-1\).

A maximal overgroup of its stabilizer \(I\) has index \(a\)
or \(b\), dividing \(z\). Since \(b<z<2b\), it must have
index \(a\). We have \(z=ka\) for \(k\ge3\) and \(ka\le23\).
The faithful action of degree \(a\) gives \(b\mid |Q|\mid a!\).
All numerical possibilities are
\[
\begin{array}{c|rrrr}
 k&4&3&3&3\\
 a&5&5&6&7\\
 b=(k-1)a+1&16&11&13&15 .
\end{array}
\]
The condition \(b\mid a!\) excludes the first three columns.
In the last column take two distinct maximal overgroups \(M,M'\)
of \(I\). Both have index seven and contain \(I\) with index
three, so \(M\cap M'=I\). The \(M\)-orbit of \(M'\) in
\(Q/M'\) has size three. But \(15\mid |Q|\) implies \(5\mid |M|\).
An element of \(M\) of order five acts on the seven cosets as
a five-cycle with two fixed points, by faithfulness. It cannot
preserve a three-element subset. This final contradiction proves
the proposition.
\end{proof}

\begin{cor}\label{co:end}
Every nonisomorphic locally integrally equivalent pair has size at
least \(24\). At size \(24\), in the faithful quotient each minimal
distinguishing subgroup \(H\) is \(\Sm_3\times C_2\). The
restrictions have no common transitive summands and their full
marks differ by two in absolute value.
\end{cor}
\begin{proof}
By Propositions~\ref{pr:sol} and \ref{pr:nonsol} one has
\(n\ge d\ge24\). If \(n=24\), taking \(N\)-fixed points and
cancelling common summands lost no points. Thus \(N\) acts
trivially on both sets, and faithfulness forces \(N=1\). Now
\(H=Q\) and Proposition~\ref{pr:sol} applies. The choice of
\(H\) was arbitrary.
\end{proof}

\section{The two actions of degree twenty-four}\label{sec:pair}

Use the presentation
\[
 D=\langle a\rangle\rtimes P,\qquad
 P=\langle s\rangle\times\langle z\rangle\iso C_2^2,\qquad
 |a|=3,\quad sas=a^{-1},\quad zaz=a .
\]
Thus \(D\iso\Sm_3\times C_2\), also dihedral of order twelve.
Let \(U\) be the three-element set \(\Z/3\) on which \(a\)
translates by one, \(s\) acts by negation and \(z\) acts trivially.
Let \(*\) denote a singleton. Use the six-element \(P\)-sets
\[
 S_0=P\sqcup2*,\qquad
 T_0=W_0\sqcup W_1\sqcup P/\langle z\rangle ,
\]
where \(P\) denotes the regular set and \(W_i\) is the regular
\(\langle z\rangle\)-set with \(s\) acting by \(z^i\). Inflate
along \(D\to P\) and define
\begin{equation}\label{eq:web}
 V_0=(U\times S_0)\sqcup T_0,\qquad
 W=(U\times T_0)\sqcup S_0 .
\end{equation}
In this section and the next we abbreviate \(V_0\) to \(V\).
These sets are Webster's \cite[(13)--(14)]{Webster}, in reverse
order. In his dihedral presentation one can take the rotation
to be \(az\) and the reflection to be \(s\).

\begin{prop}\label{pr:web}
The marks of \(W-V\) vanish at every proper subgroup of \(D\)
and its full mark is two. Its orbit decomposition with signs is
given by the following table, where each row lists stabilizers
up to conjugacy.
\[
\begin{array}{ccl}
\toprule
\text{set}&\text{orbit size}&\text{stabilizers}\\
\midrule
 V&12&1\\
  &3&P,\ P\\
  &2&\langle a,s\rangle,\ \langle a,sz\rangle,\ \langle a,z\rangle\\
\midrule
 W&6&\langle s\rangle,\ \langle sz\rangle,\ \langle z\rangle\\
  &4&\langle a\rangle\\
  &1&D,\ D\\
\bottomrule
\end{array}
\]
\end{prop}
\begin{proof}
The projection \(U\times B\to B\) for a transitive inflated
\(P\)-set \(B\) has fibres on which \(\langle a\rangle\)
acts transitively. The stabilizer of \((0,b)\) is \(P_b\).
This gives the table, including the two distinct classes of
noncentral reflections.

In \(B(D)\) the difference factors as
\[
 [W]-[V]=(1-[U])([S_0]-[T_0]).
\]
The sets \(S_0,T_0\) have equal proper marks for \(P\). Each
nonidentity involution fixes the two added points of \(S_0\)
and exactly one entire two-point orbit of \(T_0\). Thus the
marks of the product vanish on subgroups projecting properly to
\(P\). A proper subgroup surjecting onto \(P\) intersects
\(\langle a\rangle\) trivially, so is a Sylow \(2\)-subgroup.
It is conjugate to \(P\) and fixes one point of \(U\).
Finally \(U\) has no common fixed point of \(D\), while the
full marks of \(S_0,T_0\) are two and zero.
\end{proof}

\begin{cor}\label{co:unique}
Up to exchange, the actions in \eqref{eq:web} are exactly the
restrictions of Theorem~\ref{ma:size}.
\end{cor}
\begin{proof}
Corollary~\ref{co:end} supplies the group and the marks of the
difference, up to sign. By injectivity of the full mark table this
determines the virtual set. The two orbit lists in
Proposition~\ref{pr:web} have disjoint sizes, so each side is
already reduced. The positive and negative parts in the free
orbit basis determine the actual sets.
\end{proof}

Since \(D\) is solvable and not hypoelementary, this pair also
shows that the first failure of a solvable restriction test
among locally integrally equivalent arbitrary actions occurs in
degree \(24\). To make the same assertion for integral equivalence
we need the next construction.

\section{An integral isomorphism for the extremal pair}\label{sec:lift}

Isomorphisms at each prime do not in general supply a single
integral map. Here the order-three translation subgroup allows
us to work first over the Eisenstein integers. An elementary
matrix construction then matches the two residues without any
unimodularity requirement on a chosen lift of a residue map.

\subsection{A semilinear comparison}
Let \(\z\) be a primitive cube root of unity,
\(\OO=\Z[\z]\), with bar denoting complex conjugation. Give
\(\OO[S_0]\) and \(\OO[T_0]\) the indicated permutations of their
bases, with \(s\) also conjugating the coefficients. The action
of \(z\) is \(\OO\)-linear. Put
\[
 \Lambda=\OO[\langle z\rangle],\qquad
 \e: \Lambda\to\OO,\quad z\mapsto1,\qquad N=1+z.
\]
Both modules have the form \(\Lambda^2\oplus\OO^2\) over
\(\Lambda\), the last summands having trivial \(z\)-action.
Write \(J\) for the two-by-two swap matrix and \(D_z\) for
\(\operatorname{diag}(1,z)\). In these coordinates \(s\)
acts respectively by
\[
 (x,y)\longmapsto(J\bar x,\bar y),\qquad
 (x,y)\longmapsto(D_z\bar x,J\bar y).
\]
For the regular \(P\)-orbit use \(1,s\) as free generators over
\(\langle z\rangle\), and on the other side use base points of
\(W_0,W_1\).

\begin{lem}\label{le:beta}
There is an \(\OO\)-linear bijection
\(\beta: \OO[S_0]\to\OO[T_0]\) respecting both actions.
\end{lem}
\begin{proof}
Define the matrices
\[
 B=\begin{pmatrix}1&1\\ \z&z\bZ\end{pmatrix},\qquad
 C=\e(B),\qquad
 F=\begin{pmatrix}\bZ&-1\\ \z&-1\end{pmatrix},\qquad
 E=\frac{FC-I}{2}.
\]
Here \(FC=\operatorname{diag}(\bZ-\z,\z-\bZ)\).
Since \(\z+\bZ=-1\), both entries reduce to \(1\) modulo
\(2\), so \(E\) has entries in \(\OO\). Set
\begin{equation}\label{eq:beta}
 \beta(x,y)=(Bx+Ny,\ E\e(x)+Fy),
\end{equation}
with augmentation entrywise. All the terms are \(\Lambda\)-linear
since \(zN=N\). For \(s\)-equivariance we have
\[
 BJ=D_z\bar B,\qquad CJ=\bar C,\qquad F=J\bar F.
\]
Hence \(FCJ=J\overline{FC}\) and \(EJ=J\bar E\).
Together with \(D_zN=NI\) these identities give equivariance of
\eqref{eq:beta} for the two semilinear actions.

It remains to check the determinant on the underlying free
\(\OO\)-modules of rank six. Over the fraction field, evaluate
the two free coordinates at \(z=-1\) and \(z=1\), using identical
changes of basis on source and target. On the negative eigenspace
the matrix is \(B(-1)\) with determinant \(-\bZ-\z=1\).
On the positive eigenspace we obtain
\[
 \begin{pmatrix} C&2I\\ E&F\end{pmatrix}
 \ \longrightarrow\
 \begin{pmatrix} C&2I\\ -I/2&0\end{pmatrix}
\]
by subtracting \(F/2\) times the top block row from the bottom
one. The last matrix has determinant one, as swapping its two
block columns has positive sign. The calculation in the fraction
field proves that the original integral determinant is one.
No division by two enters the inverse over \(\OO\).
\end{proof}

\subsection{The congruence along the translation subgroup}
For \(\pp=(1-\z)\) we have \(\OO/\pp=\F_3\), with conjugation
acting trivially. The two evaluations \(a\mapsto1,\z\) give
\begin{equation}\label{eq:fibre}
 \Z[\langle a\rangle]\iso
 \{(u,w)\in\Z\oplus\OO:u\bmod3=w\bmod\pp\}.
\end{equation}
Indeed evaluation at \(\z\) is surjective and its kernel is the
additive span of \(1+a+a^2\), whose augmentation is three.
Thus any lift of the second coordinate can be corrected to the
prescribed first coordinate exactly under the given congruence,
and the simultaneous kernel is zero.

Let \(A_S=\Z[S_0]\) and \(A_T=\Z[T_0]\). Identify \(U\)
with the translations. The two actions in \eqref{eq:web}
give lattices of triples
\begin{align*}
 \Z[V]&=\{(x,y,w)\in A_S\oplus A_T\oplus\OO[S_0]:
                         x\bmod3=w\bmod\pp\},\\
 \Z[W]&=\{(x,y,w)\in A_S\oplus A_T\oplus\OO[T_0]:
                         y\bmod3=w\bmod\pp\}.
\end{align*}
In the second formula the pure summand is placed first.
Translation acts trivially on the first two entries and multiplies
the last entry by \(\z\). The inversion of the translation by
\(s\) gives precisely the semilinear action of Lemma~\ref{le:beta}.

\begin{prop}\label{pr:integral}
The permutation lattices of \(V\) and \(W\) are isomorphic over
\(\Z[D]\).
\end{prop}
\begin{proof}
Reduce \(\beta\) modulo \(\pp\) to get a \(P\)-isomorphism
\(b: \F_3[S_0]\to\F_3[T_0]\). Lift \(b\) and \(b^{-1}\)
separately to integral \(P\)-maps \(f:A_S\to A_T\) and
\(g:A_T\to A_S\) by choosing entries constant on pair orbits.
Consider the automorphism of \(A_S\oplus A_T\)
\[
 A=
 \begin{pmatrix}I&0\\ f&I\end{pmatrix}
 \begin{pmatrix}I&-g\\0&I\end{pmatrix}
 \begin{pmatrix}I&0\\ f&I\end{pmatrix}.
\]
Each shear is invertible for arbitrary lifts. Modulo three,
\[
 A\equiv
 \begin{pmatrix}0&-b^{-1}\\ b&0\end{pmatrix}.
\]
Therefore the second coordinate of \(A(x,y)\) reduces to
\(b(x\bmod3)\), the reduction of \(\beta(w)\) when the source
congruence holds. Conversely the inverse has first coordinate
reducing to \(b^{-1}\) of the second. Thus \(A\oplus\beta\) identifies the two lattices of triples.
It commutes with \(P\) by construction and with \(a\) by
\(\OO\)-linearity on the last entry.
\end{proof}

This proves Theorem~\ref{ma:size}, using Corollaries~\ref{co:end}
and~\ref{co:unique}. The same integral map remains an isomorphism
after base change to any commutative coefficient ring.

\section{What equality of geometric classes detects}\label{sec:cohom}

We now work over a field \(k\) of characteristic zero. Let
\(\Gamma=\gal(\bar k/k)\). For a finite Galois extension \(K/k\)
with group \(G\), finite \'etale schemes split by \(K\) correspond
to finite \(G\)-sets by geometric points \cite{Stacks}.
Write \(E_X\) for the scheme associated to \(X\), so that
\(E_{G/H}=\spec K^H\). Disjoint union and products give a map
\(B(G)\to R\). In this section we prove the implication
\[
 [E_X]=[E_Y]\text{ in a target of \eqref{eq:targets}}
 \quad\Longrightarrow\quad
 \F_p[X]\iso\F_p[Y]\text{ for every }p.
\]
Keeping direct sum information in cohomology is essential. In the
ordinary Grothendieck group defined using all exact sequences,
different extensions with the same factors become equal.

\subsection{Split realization}
Fix \(p\), let \(A_p\) be the split Grothendieck ring of
finite-dimensional continuous \(\F_p\)-representations of
\(\Gamma\), and denote its classes by square brackets. The defining
relations are \([V\oplus W]=[V]+[W]\). Multiplication is tensor
product over \(\F_p\). Every finite collection of representations
factors through a common finite quotient, because the coefficient
field is finite. Decompositions and morphisms are unchanged by
inflation. It follows from Krull--Schmidt that the additive group
of \(A_p\) is free on indecomposable isomorphism classes.
Write \(u=[\F_p(-1)]\), a unit in \(A_p\).

\begin{prop}\label{pr:realization}
There is a ring homomorphism
\[
 h_p:R\longrightarrow A_p[v],\qquad
 [Z]\longmapsto\sum_{i\ge0}
 [H^i_{\et}(Z_{\bar k},\F_p)]v^i
 \quad\text{for smooth projective }Z.
\]
It sends \(\Lef\) to \(uv^2\) and satisfies
\(\deg_v h_p([T])\le2\dim T\) for every nonempty variety \(T\).
\end{prop}
\begin{proof}
By the blowup presentation of Bittner
\cite[Theorem 3.1]{Bittner} it suffices to check additivity
under disjoint union and the blowup relation for smooth projective
varieties. We give details of the splitting for finite coefficients,
using proper base change, the projective bundle formula, Gysin
maps and the divisor self-intersection formula in \'etale cohomology
\cite{Milne,SGA}. The maps below are defined over \(k\), and
hence are equivariant after passage to \(\bar k\).

Let \(f: \widetilde Z\to Z\) be the blowup along \(B\) of pure
codimension \(c\ge1\), with exceptional divisor
\(j:D'\incl\widetilde Z\), projection \(q:D'\to B\), and
\(\xi=c_1(\OO_{D'}(1))\). Write \(H^i\) for geometric
cohomology with the chosen coefficients. The projective bundle
formula gives
\[
 H^i(D')=\bigoplus_{a=0}^{c-1}
     \xi^a q^* H^{i-2a}(B)(-a).
\]
The common open complement of \(B\) and \(D'\) gives the
blowup exact sequence
\begin{equation}\label{eq:blowseq}
 \cdots\to H^i(Z)\to H^i(\widetilde Z)\oplus H^i(B)
  \xrightarrow{j^*-q^*} H^i(D')\to H^{i+1}(Z)\to\cdots .
\end{equation}
Indeed the map between the two localization triangles for
compactly supported cohomology is the identity on that open
complement. Taking its cones yields \eqref{eq:blowseq}.

The displayed arrow has an equivariant right inverse. On the
\(a=0\) term use the negative of the copy of \(H^i(B)\).
For \(a\ge1\) send \(\xi^a q^*b\) to
\(-j_*(\xi^{a-1}q^*b)\) in the first summand, using
\(j^*j_*(x)=-\xi x\) because the normal bundle is
\(\OO_{D'}(-1)\). Surjectivity in the preceding degree also
makes the map from \(H^i(Z)\) injective. This proves the
relation in the split group, in every degree. Centers with
different codimensions are handled component by component.

The K\"unneth isomorphism over the coefficient field proves
multiplicativity on generators, and the cohomology of \(\mathbb P^1\)
gives \(h_p(\Lef)=uv^2\). For the degree bound, a smooth
projective variety of dimension \(e\) has no cohomology above
\(2e\). An arbitrary \(T\) is a combination of smooth projective
classes of dimension at most \(\dim T\). To see the dimension
control directly, stratify into smooth quasi-projective pieces,
take projective closures, resolve without changing the smooth
open pieces, and subtract the smaller-dimensional boundaries
by induction. This uses resolution in characteristic zero as
in \cite{Bittner}.
\end{proof}

\subsection{Filtration and changes of coefficients}
Equip \(M\) with the decreasing filtration in which \(F^jM\)
is generated additively by \([T]\Lef^{-a}\) with \(a\ge0\)
and \(\dim T-a\le-j\). Use the rational spans of these
subgroups for \(M\otimes\Q\). By Proposition~\ref{pr:realization}
the map on \(M\) takes \(F^jM\) to Laurent polynomials in \(v\)
with exponent at most \(-2j\). It consequently extends to
\[
 \widehat M\longrightarrow A_p((v^{-1})),\qquad
 \widehat{M\otimes\Q}\longrightarrow
                 (A_p\otimes\Q)((v^{-1})).
\]
In fact in a Cauchy sequence every coefficient above any prescribed
lower bound eventually stabilizes, and all exponents are bounded
above. This argument does not require separatedness of the
original dimension filtration.

Ekedahl's presentation \cite[Theorem 1.2]{Ekedahl} gives
\begin{equation}\label{eq:stack}
 S=R[\Lef^{-1},(\Lef^j-1)^{-1}:j\ge1].
\end{equation}
The map from \(S\) to \(\widehat M\) uses
\((\Lef^j-1)^{-1}=\sum_{b\ge1}\Lef^{-jb}\).
For the two targets obtained by tensoring with \(\Q\) after the
fact, compose with the map to series with rationalized coefficients
and extend the resulting map by \(\Q\)-linearity. Finally, every
nonzero polynomial over \(\Q\) in \(uv^2\) has a unit as its
leading coefficient in \(A_p\otimes\Q\). Factoring out the
leading monomial exhibits an inverse Laurent series in \(v^{-1}\).
This deals with \(R\otimes_{\Z[t]}\Q(t)\).

For \(E_X\) only degree zero contributes, and its class is
\([\F_p[X]]\) inflated from \(G\), using characteristic functions
of the geometric points. Equality in any of the six targets
therefore gives equality of the split classes at least in
\(A_p\otimes\Q\), and hence in \(A_p\) by torsion freeness.
Krull--Schmidt gives the isomorphism, which descends through
inflation. As \(p\) was arbitrary, this proves the desired
implication. In particular the two degrees are the same.
The rigidity assertion of Theorem~\ref{ma:geometry} follows
from Theorem~\ref{ma:size}, since equality in \(M\) also passes
to the completion.

\begin{ex}
Consider the pair of six-element sets \(S_0,T_0\) for \(P\) from
Section~\ref{sec:pair}. Their marks agree at cyclic subgroups.
Their Brauer quotients at \(P\) in characteristic two have
dimensions two and zero, respectively. Thus the three quadratic
fields of a biquadratic extension, taken in disjoint union, cannot
have the same class in any of \eqref{eq:targets} as the biquadratic
field with two rational points added. This resolves the comparison
of finite \'etale classes in \cite[Example 2.14]{LSZ} in these
targets and in \(M\). The blowup relation also distinguishes the two
plane blowups at the respective centers in that example, since
the difference of their classes is \(\Lef\) times the difference
of the centers.
\end{ex}

\section{Integral comparison and classes of tori}\label{sec:torus}

Fix a splitting extension \(K/k\) as above. For each \(G\)-set
\(X\) let
\[
 \mathcal T_X=\res_{E_X/k}\Gm
\]
be the torus of units of its \'etale algebra. The lattice of
characters of \(\mathcal T_X\) is \(\Z[X]\). An isomorphism of
permutation lattices gives inverse Laurent monomial maps over
\(K\) with integer exponent matrices. Equivariance makes these
maps descend to \(k\). Thus integral equivalence gives isomorphic
tori, with no isogeny ambiguity.

\subsection{A polynomial in the Burnside ring}
We recall a useful form of the class calculation of R\"okaeus
\cite{Rok}. Let \(\theta:B(G)\to R\) denote the map by finite
\'etale schemes, also applied coefficientwise to polynomials.
The following proof records all marks of the polynomial at once.

\begin{lem}\label{le:torus}
There is a polynomial \(P_X(t)\in B(G)[t]\) satisfying
\[
 \theta(P_X)(\Lef)=[\mathcal T_X],\qquad
 \mk H(P_X)(t)=\prod_{O\in H\orb X}(t^{|O|}-1)
 \quad(H\le G).
\]
If \(n=|X|\ge1\) it is monic of degree \(n\) with coefficient
\(-[X]\) at \(t^{n-1}\).
\end{lem}
\begin{proof}
Start with \(P_\varnothing=1\). For nonempty \(X\), stratify
the affine space \(\res_{E_X/k}\A^1\) of dimension \(n\) by
the support of the nonzero coordinates after splitting. The
subsets in each \(G\)-orbit give one descended stratum.
For a representative \(B\subsetneq X\) with setwise stabilizer
\(G_B\), its stratum is the torus for \(B\) over \(K^{G_B}\),
viewed over \(k\) by composition. Indeed after scalar extension
one recovers precisely the indicated disjoint collection of
supports with its descent action. Viewing the class over \(k\)
corresponds on the finite \'etale coefficients to additive induction,
and multiplication by the affine line over \(K^{G_B}\) becomes
multiplication by \(\Lef\). Hence the recursive formula
\[
 P_X(t)=t^n-
 \sum_{B\in G\orb\{B\subsetneq X\}}
       \ind_{G_B}^G P_B(t)
\]
has the required geometric interpretation, with \(P_B\) formed
for \(G_B\) and induction applied coefficientwise.

The mark of an induced set is the sum over fixed cosets of the
fixed points in the corresponding fibres. Here those cosets
index precisely the \(H\)-stable supports in the given orbit.
Using induction on \(n\), adding all proper-support contributions
to the proposed full-support product gives
\[
 \sum_{\mathcal B\subseteq H\orb X}
              \prod_{O\in\mathcal B}(t^{|O|}-1)
 =\prod_{O\in H\orb X}\bigl(1+(t^{|O|}-1)\bigr)=t^n .
\]
This verifies the marks. Their leading coefficients are one,
and at degree \(n-1\) one chooses \(-1\) from precisely one
singleton orbit. The resulting coefficient is \(-\mk H(X)\).
Lemma~\ref{lem:table} finishes the proof.
\end{proof}

\subsection{Coefficient extraction without denominators}
We include a general consequence to explain why the integral
equivalence in Theorem~\ref{ma:stab} also gives equal geometric
classes in the localized targets. It is not necessary to assume
any independence of powers of \(\Lef\) over the image of \(B(G)\).

\begin{lem}\label{le:extract}
If \(c_0,\ldots,c_a\in B(G)\) and
\(\sum_{j=0}^a\theta(c_j)\Lef^j=0\) in \(R\), every
\(\theta(c_j)\) maps to zero in \(S\).
\end{lem}
\begin{proof}
For quasi-projective \(Z\) write \(\sigma_w([Z])=\sum_{n\ge0}[\sym^n Z]w^n\) for its symmetric-power series.
The scissor relation becomes a product by stratifying according
to the length supported on the closed part. By stratification
this gives a homomorphism from \(R\) additively to the multiplicative
group \(1+wR[[w]]\), as in the motivic zeta function
\cite{Kapranov,GLM}. Thus the operations
\[
 \psi_b(x)=[w^b]\,\frac{w\,\sigma'_w(x)}{\sigma_w(x)}
 \qquad (b\ge1)
\]
are additive and defined over the integers.

We claim that \(\psi_b(\Lef x)=\Lef^b\psi_b(x)\). For a
quasi-projective \(Z\), consider the projection
\[
 \sym^n(\A^1\times Z)\longrightarrow\sym^n Z.
\]
Stratify the base by the multiplicities of the distinct geometric
support points. After ordering those points on a given stratum,
the inverse image is a product of symmetric powers of the affine
line, one for each point, of total dimension \(n\). Each
\(\sym^d\A^1\) has the affine coordinates furnished by the
coefficients of the monic polynomial of degree \(d\). Relabeling
support points of equal multiplicity acts by permuting equal
coordinate blocks. This gives a vector bundle by descent along
the finite \'etale cover ordering the support. Here the usual
multiplicity strata are quotients of the distinct-point loci by
the free relabeling groups, in characteristic zero. We obtain
\(\sigma_w(\Lef x)=\sigma_{\Lef w}(x)\), giving the claim and
its iterates.

For finite \'etale schemes the symmetric powers correspond to
multisets, so the same operations may be performed first in
\(B(G)\). A multiset fixed by \(H\) has constant multiplicity on
each \(H\)-orbit. Hence on a \(G\)-set \(X\)
\[
 \mk H(\sigma_w(X))=\prod_{O\in H\orb X}(1-w^{|O|})^{-1},
 \qquad
 \mk H(\psi_b(X))=\sum_{\substack{O\in H\orb X\\|O|\mid b}}|O|.
\]
For \(b\) prime to \(|G|\) only singletons contribute. All
marks then agree with those of \(X\). By additivity and
injectivity the operations fix all \(\theta(c_j)\) for these
\(b\).

Apply the operations to the given relation for
\(b=1+i|G|\), \(0\le i\le a\). This yields
\[
 \sum_{j=0}^a (\Lef^{j|G|})^i\,\Lef^j\theta(c_j)=0 .
\]
The Vandermonde determinant is a product of differences
\(\Lef^{j|G|}-\Lef^{h|G|}\) with \(j>h\). Each difference is
a unit in \(S\) by \eqref{eq:stack}. Inverting this matrix and
then \(\Lef^j\) proves the assertion.
\end{proof}

\begin{cor}\label{co:torus}
Integrally equivalent \(G\)-sets give equal finite \'etale
classes in all six targets of \eqref{eq:targets}.
\end{cor}
\begin{proof}
Their common degree \(n\) can be taken positive. The difference
of the two polynomials from Lemma~\ref{le:torus} vanishes at
\(\Lef\) in \(R\) because the tori are isomorphic. Apply
Lemma~\ref{le:extract} at degree \(n-1\). The other five targets
receive maps from \(S\), by \eqref{eq:stack} and the geometric
series used in Section~\ref{sec:cohom}.
\end{proof}

In particular the comparisons proved here fit into implications
from integral equivalence to equality of stack classes, and from
there to local integral equivalence by the split realization.
We have used neither converse.

\section{Sharpness and the exact set of bad places}\label{sec:local}

We give an explicit ordinary-ring relation and a local refinement
of Theorem~\ref{ma:geometry}. The refinement depends on the
group forced by equality in the degree bound. It would not follow
just from the existence of some example on \(24\) points.

\subsection{An annihilating polynomial}
Take \(K/k\) with Galois group \(D\) and the two sets \(V,W\)
of \eqref{eq:web}. Define
\[
 f(t)=t(t^6-1)(t^4-1)(t^3-1)^2(t^2-1)^2(t-1)^2 .
\]
\begin{prop}\label{pr:factor}
In \(B(D)[t]\) there is an identity
\[
 P_V(t)-P_W(t)=f(t)([W]-[V]).
\]
In \(K_0(\Var_k)\) one has
\(f(\Lef)([E_W]-[E_V])=0\).
\end{prop}
\begin{proof}
At every proper subgroup the restrictions are isomorphic, so the
polynomial marks on the left agree by Lemma~\ref{le:torus}.
At \(D\) the difference is
\begin{align*}
 &(t^{12}-1)(t^3-1)^2(t^2-1)^3\\
 &\hspace{30mm}{}-(t^6-1)^3(t^4-1)(t-1)^2 .
\end{align*}
Pull out \((t^6-1)(t^3-1)^2(t^2-1)(t-1)^2\). The remaining
factor is
\begin{align*}
 (t^6+1)(t+1)^2-(t^3+1)^2(t^2+1)
 &=2t(t^6-t^4-t^2+1)\\
 &=2t(t^2-1)(t^4-1).
\end{align*}
Thus the full mark equals \(2f(t)\). The full mark of \(W-V\)
is two, and all its other marks vanish. The polynomial identity
follows by injectivity coefficient by coefficient, with no division
in \(R\). The tori are isomorphic by Proposition~\ref{pr:integral},
giving the second assertion.
\end{proof}

The multiplier is a unit after \eqref{eq:stack}. It also has a
direct geometric meaning. If \(A_d=\A^d_k\setminus\{0\}\), take
\[
 B=\A^1_k\times A_6\times A_4\times A_3^2\times A_2^2\times A_1^2 .
\]
Then \(E_W\times B\) and \(E_V\times B\) have equal classes in
\(R\). The powers here are Cartesian powers. The factors
\(A_d\) are essential to the stated argument, which does not
cancel them in \(M\).

\subsection{What can happen over the completions of \(\Q\)?}
For a pair of finite \'etale schemes over \(\Q\) define
\[
 \mathcal B(V,W)=\{v:V_{\Q_v}\not\iso W_{\Q_v}\},\qquad
 \mathcal P=\{3\}\cup\{p\text{ prime}:p\equiv2\pmod3\}.
\]
These bad places measure isomorphism as schemes over the indicated
local field. We use standard facts on inertia and residue fields as
in \cite[Chapters I and IV]{Local}.

\begin{thm}\label{th:places}
For degree-\(24\) schemes with locally integrally equivalent
geometric point sets, \(\mathcal B(V,W)\) is a finite subset
of \(\mathcal P\). Conversely every finite subset of \(\mathcal P\),
including the empty set, is attained by infinitely many globally
nonisomorphic pairs with integrally equivalent geometric point
sets and equal classes in all six targets of \eqref{eq:targets}.
\end{thm}

\begin{proof}
Take the Galois extension corresponding to the common kernel of
the actions on the geometric points. At a place \(v\), local
isomorphism is equivalent to isomorphism on restriction to a
decomposition group \(D_v\), since the local Galois group maps
onto \(D_v\). Cyclic subgroups see isomorphic restrictions,
so the infinite place and all unramified places are excluded.
In particular the bad set is finite.

If the restrictions differ, choose a subgroup of \(D_v\) minimal
for differing marks. This subgroup is still minimal under inclusion
inside the global group, since every subgroup of it lies in \(D_v\).
Theorem~\ref{ma:size} shows that it is a copy of
\(D=\Sm_3\times C_2\). Suppose \(v=p\equiv1\pmod3\). Then
\(p\ge7\), so \(D\) injects into the quotient of \(D_v\) by
the wild inertia subgroup, whose order is a power of \(p\). In this tame quotient the inertia
group \(I\) is cyclic, the quotient by \(I\) is cyclic and
conjugation by a lift of arithmetic Frobenius acts on \(I\)
by the \(p\)-th power. In particular every element of order
three in \(I\) is central in the tame quotient. But
\([D,D]=\langle a\rangle\) lies in \(I\), as the residue
quotient is abelian, and \(s\) inverts \(a\). This contradiction
proves the necessity.

For sufficiency let \(\mathcal B\subset\mathcal P\) be finite
and write
\[
 c=\prod_{p\in\mathcal B,\ p\ne3}p,\qquad A=3c .
\]
Take a prime \(q\equiv1\pmod3\), so \(q\nmid A\), and put
\(b=\pm cq\), choosing the sign to give
\[
 b\equiv
 \begin{cases}
  2\pmod3&\text{if }3\in\mathcal B,\\
  1\pmod3&\text{if }3\notin\mathcal B .
 \end{cases}
\]
Let \(K_0\) be the splitting field of \(x^3-A\), and let
\(K=K_0(\sqrt b)\). The cubic is Eisenstein at \(3\) and its
discriminant is \(-27A^2\), with nonsquare class \(-3\).
Thus \(K_0\) has group \(\Sm_3\) with unique quadratic subfield
\(\Q(\sqrt{-3})\). The odd valuation of \(b\) at \(q\) ensures
that \(\Q(\sqrt b)\) is nontrivial and distinct from that field.
It follows that \(K\) has group \(D\). Use \(E_V,E_W\) for
this extension, with the actions of \eqref{eq:web}. The local
schemes differ exactly where \(D_v=D\), by
Proposition~\ref{pr:web} and Lemma~\ref{lem:table}.

At each \(p\mid c\) the cubic is Eisenstein over \(\Q_p\).
The cube roots of unity generate the unramified quadratic
extension, since \(p\equiv2\pmod3\) and \(p\ne3\). This includes
\(p=2\), where \(x^2+x+1\) is irreducible and separable modulo
two. The local cubic splitting group is therefore \(\Sm_3\),
and its unique quadratic subextension is unramified. In contrast
\(v_p(b)=1\) makes the extra quadratic extension ramified, by
Eisenstein. The two extensions have trivial intersection and
the decomposition group is all of \(D\).

At \(3\) the cubic is again Eisenstein, with discriminant of
odd valuation. Its splitting group is \(\Sm_3\) with ramified
quadratic subextension \(\Q_3(\sqrt{-3})\). The unit \(b\)
gives either the unramified quadratic extension or a square by
the two residue conditions, so the full group occurs exactly
when \(3\in\mathcal B\). At every other finite prime, except
those already treated dividing \(c\), the cubic discriminant is
a unit. Its splitting field is unramified there, and the projection
of \(D_v\) to \(\Sm_3\) is cyclic. Thus \(D_v\) is proper even
when the extra quadratic extension ramifies.

There are infinitely many choices of \(q\). Indeed if a finite
list contained all primes congruent to one modulo three, take
\(u\) divisible by three and by all those primes, with \(u>1\).
A prime divisor of \(u^2+u+1\) is outside the list and different
from three, and \(u\) has order three modulo that prime.
The fields \(K\) for distinct choices are distinct by ramification
at \(q\). Each action is faithful by the table in
Proposition~\ref{pr:web}, so each scheme determines \(K\) as
its minimal normal splitting field. This gives infinitely many
pairs. The asserted integral and geometric comparisons follow
from Propositions~\ref{pr:integral} and \ref{pr:factor}.
\end{proof}

Taking \(\mathcal B=\varnothing\) and \(\mathcal B=\{3\}\)
completes Theorem~\ref{ma:geometry}. In the first case the side
with no rational point has points over every completion, since
its partner has two rational points. In the second, local failure
is witnessed by the full mark over \(\Q_3\). The proof gives an
exact description of all possible failure sets in the first
degree of ambiguity, whether the initial comparison comes from
integral lattices or from any of the six geometric targets.

\subsection{Prescribing bad places over any number field}
The congruence condition has an intrinsic form. Write \(q_v\)
for the cardinality of the residue field at a finite place \(v\)
of a number field \(k\), and put
\[
 \mathcal P_k=\{v\text{ finite}:q_v\not\equiv1\pmod3\}.
\]
For a pair \(V,W\) over \(k\), let \(\mathcal B_k(V,W)\)
denote the places at which their base changes to \(k_v\) are
nonisomorphic.

\begin{thm}\label{th:generalplaces}
The possible sets \(\mathcal B_k(V,W)\) for locally integrally
equivalent geometric point sets of degree \(24\) are precisely
the finite subsets of \(\mathcal P_k\). For each such subset one
can require integral equivalence, equality in all the targets in
\eqref{eq:targets}, and nonisomorphism over \(k\). One can choose
infinitely many such pairs with jointly linearly disjoint normal
splitting fields over \(k\).
\end{thm}

\begin{proof}
The necessity proof of Theorem~\ref{th:places} carries over
with one adjustment. A place of residue characteristic two
can have \(q_v\equiv1\pmod3\). Instead of embedding all of
\(D\) into the tame quotient, take its subgroup \(\Sm_3\).
For residue characteristic different from three, this subgroup
has trivial intersection with wild inertia, since it has no
nontrivial normal \(p\)-subgroup for \(p\ne3\). The tame
quotient would have to contain a copy of \(\Sm_3\). Its
commutator of order three lies in tame inertia, on which
Frobenius acts by the \(q_v\)-power map. If
\(q_v\equiv1\pmod3\) this subgroup is central, an
impossibility. At an infinite place the decomposition group is
cyclic, and at all but finitely many finite places it is likewise
cyclic.

For the converse let \(S'\subset\mathcal P_k\) be finite and
let \(B/k\) be a given finite Galois extension to be avoided.
We first construct a cubic whose splitting field \(K_0\) has
group \(\Sm_3\), is disjoint from \(B\), and has full local
group at every \(v\in S'\). We will then choose a quadratic
extension to control where the enlarged local group is the
entire product.

At \(v\in S'\) choose a uniformizer \(\pi_v\). If the residue
characteristic is different from three, prescribe a monic cubic
sufficiently close to
\[
 x^3-\pi_v.
\]
This polynomial is Eisenstein, and its discriminant has square
class \(-3\), giving the unramified quadratic extension because
\(q_v\equiv2\pmod3\). Indeed \(x^2+x+1\) has no root over
the residue field and is separable there. This verification
works in residue characteristic two as well. If \(v\mid3\),
use instead
\[
 x^3+\pi_v x+\pi_v,\qquad
 \operatorname{disc}=-\pi_v^2(4\pi_v+27).
\]
It is Eisenstein and its discriminant has valuation three, since
\(v(4\pi_v)=1\) and \(v(27)\ge3\) for normalized \(v\).
Thus it has a ramified discriminant quadratic extension, even
if \(k_v\) contains the cube roots of unity. In both cases the
local splitting group is \(\Sm_3\). Eisenstein conditions and
the nonzero discriminant square class persist on an open
neighborhood of the coefficients. The latter assertion follows
from openness of the subgroup of squares in \(k_v^\times\),
by Hensel's lemma, including at dyadic places.

Choose two further finite places outside \(S'\), unramified
in \(B\), of residue characteristic greater than three. At one
impose an Eisenstein condition for irreducibility. At the other
impose a sufficiently close approximation to
\[
 (x^2-\pi)(x-1)
\]
for a local uniformizer \(\pi\). The simple root lifts by
Hensel's lemma, and the remaining quadratic is Eisenstein
because its linear coefficient reduces to zero and its constant
term has valuation one. Inertia thus contains a transposition.
Weak approximation of coefficients \cite{Neukirch} supplies a
monic cubic over \(k\) meeting this finite list of conditions.
Its group is transitive and contains a transposition, hence is
\(\Sm_3\). The normal subgroup fixing \(K_0\cap B\) contains
that inertia transposition since \(B\) is unramified at this
place. As transpositions generate \(\Sm_3\) by conjugacy,
\(K_0\cap B=k\).

At each \(v\in S'\) choose a local quadratic field distinct
from the discriminant field of the cubic. A ramified quadratic
field suffices when \(v\nmid3\), and the unramified quadratic
field suffices when \(v\mid3\). At each finite place outside
\(S'\) ramified in \(K_0\) prescribe the trivial square class.
Finally choose a new finite place of odd residue characteristic
outside these lists, unramified in \(BK_0\), and prescribe a
square class of valuation one. By weak approximation choose
\(b\in k^\times\) in all these open square classes. The field
\(k(\sqrt b)\) is ramified at the new place, so is disjoint
from \(BK_0\). It follows that \(K=K_0(\sqrt b)\) has group
\(D\) and is linearly disjoint from \(B\).

At \(v\in S'\) the two local splitting fields have trivial
intersection, since \(\Sm_3\) has a unique subgroup of index
two and the extra quadratic field differs from its fixed field.
Thus \(D_v=D\). Outside \(S'\), either the cubic splitting
field is unramified with cyclic decomposition group or the
additional square root already belongs to \(k_v\). In each
case \(D_v\) is proper. Applying Proposition~\ref{pr:web}
gives exactly \(S'\), and Proposition~\ref{pr:factor} supplies
the geometric assertion. Taking \(B\) successively to be the
compositum of the preceding choices proves joint disjointness.
\end{proof}

\begin{cor}\label{co:localfield}
Let \(F\) be a finite extension of \(\Q_p\), with residue
cardinality \(q\). If \(q\equiv1\pmod3\), the rigidity conclusion
of Theorem~\ref{ma:geometry} holds over \(F\) through degree
\(24\). Otherwise it is already sharp over \(F\) at degree
\(23\) in the six targets \eqref{eq:targets}.
\end{cor}
\begin{proof}
For the first assertion the faithful splitting group over \(F\)
itself would have to contain \(D\) at the first discrepancy.
The tame quotient argument in Theorem~\ref{th:generalplaces}
excludes this. For the converse use the displayed local cubics
in that proof and a distinct quadratic field to realize all
of \(D\) over \(F\). The associated schemes have unequal full
marks and equal classes by Proposition~\ref{pr:factor}.
\end{proof}

\section{Two sources of transitive comparisons}\label{sec:seed}

We return to finite groups. The preceding degree-\(24\) construction
used disconnected actions. Our task now is to alter the stabilizers
of transitive actions while retaining either an integral comparison
or both integral and solvable comparisons. The transitive examples
used as input have isomorphic stabilizers. The alteration of their
abstract groups will be carried out in Section~\ref{sec:encode}.

\subsection{A solvable group and an integral group-ring unit}
We use the following result of Hertweck on the normalizer problem,
in the form recorded in \cite[Theorem 3.7]{Baechle}. For the role
of this result in the isomorphism problem for integral group rings
see \cite{Hertweck}.

\begin{thm}[Hertweck]\label{th:hertweck}
There is a finite metabelian group \(E\), a non-inner automorphism
\(\alpha\) of \(E\) and a unit \(u\in\Z[E]^\times\) satisfying
\(\alpha(b)=ubu^{-1}\) for every \(b\in E\).
\end{thm}

The distinction between a unit and a group element makes this
theorem useful for the permutation problem. The left action of
\(E\) on its regular set has centralizer the right translations.
On the lattice, its endomorphism ring contains all right
multiplications by elements of the group ring.

\begin{prop}\label{pr:diag}
There are two nonconjugate core-free subgroups of a finite
metabelian group whose transitive actions are integrally equivalent
and fail solvable equivalence.
\end{prop}
\begin{proof}
Start with \(G=E\times E\). On the set \(E\) take the actions
\[
 (a,b)\cdot x=axb^{-1},\qquad
 (a,b)* x=ax\alpha(b)^{-1}.
\]
They are transitive by the first factor. Their stabilizers at the
identity are respectively the diagonal \(H_1\) and the graph
\(H_2=\{(\alpha(b),b):b\in E\}\). Conjugation by \((c,d)\)
takes the diagonal to the graph of conjugation by \(cd^{-1}\).
Thus the two stabilizers are nonconjugate.

On the lattices, right multiplication by \(u^{-1}\) intertwines
the actions because
\[
 (axb^{-1})u^{-1}=a(xu^{-1})\alpha(b)^{-1}.
\]
It is an integral isomorphism with inverse right multiplication
by \(u\). Both permutation actions have the same kernel, by the
argument of Remark~\ref{re:kernel}. The kernel of the first is the
diagonal copy of \(Z(E)\), as one sees by applying an element to
\(1\) and then to arbitrary \(x\). Quotient by this common kernel.
The resulting sets are faithful and remain nonisomorphic, since an
isomorphism would inflate to one for the original pair. The quotient
is metabelian and hence solvable. Restricting to the entire ambient
group distinguishes the actions.
\end{proof}

This answers Sutherland's Question 3.6 affirmatively. In this
particular construction the subgroups before passage to the
quotient are both isomorphic to \(E\). The unit commutes with
central elements of \(E\), so after quotient they are both
isomorphic to \(E/Z(E)\). Thus a further idea is needed to
distinguish their abstract groups.

\subsection{Scott's pair and its solvable restrictions}
We also use Scott's theorem \cite{Scott}, as stated in
\cite[Theorem 1]{Prasad}. Its usefulness for solvable equivalence
was already recognized in the arithmetic applications
\cite{Prasad,Suth}.

\begin{thm}[Scott]\label{th:scott}
There are nonconjugate subgroups \(H_1,H_2\iso\Alt_5\)
of \(\PSL_2(\F_{29})\) with integrally equivalent coset actions.
\end{thm}

\begin{lem}\label{le:solvtest}
If \(G/H_1\) and \(G/H_2\) are locally integrally equivalent
and every solvable subgroup of either \(H_i\) is hypoelementary,
then the actions are solvably equivalent.
\end{lem}
\begin{proof}
For a solvable \(B\le G\), if both marks are zero there is
nothing to check. If either is positive, \(B\) lies in a
conjugate of the corresponding \(H_i\), so is hypoelementary.
Then the two marks agree by Proposition~\ref{pr:conlon}.
Since this holds for all solvable \(B\), Lemma~\ref{lem:table}
gives the result.
\end{proof}

Every proper subgroup of \(\Alt_5\) is hypoelementary. Indeed
an intransitive subgroup on five letters either fixes a point
or preserves a partition of sizes two and three. It thus lies
in \(\Alt_4\) or in
\((\Sm_2\times\Sm_3)\cap\Alt_5\iso\Sm_3\).
The former has a normal Klein four-group with cyclic quotient
of order three, and the latter has a normal cyclic subgroup of
order three with quotient of order two. A transitive subgroup
has order divisible by five. Its number of Sylow \(5\)-subgroups
is congruent to one modulo five and at most six, the number
in \(\Alt_5\). If it contains all six it contains every five-cycle,
which generate \(\Alt_5\) since they generate a nontrivial normal
subgroup of this simple group. Otherwise it lies in the normalizer
of a Sylow \(5\)-subgroup, a group of order ten with cyclic
quotient by that subgroup. By heredity this proves the assertion.
Lemma~\ref{le:solvtest} now gives solvable equivalence for
Theorem~\ref{th:scott}.

\subsection{A separate elementary input for solvable equivalence}
For the question about solvable equivalence alone there is a
construction using an arbitrary nonsolvable group \(P_0\).
We give it to make explicit which tests an embedding into a
symmetric group preserves. It uses the top Burnside idempotent
\cite{Gluck} and the passage to symmetric groups used by Beaulieu
and Webster \cite[\S4]{Webster}.

\begin{prop}\label{pr:elementary}
For every finite nonsolvable group \(P_0\) there are embeddings
\(\iota_1,\iota_2:P_0\incl\Sm_d\) for some \(d\) whose images
are nonconjugate and solvably equivalent.
\end{prop}
\begin{proof}
Form the integral virtual \(P_0\)-set
\[
 Z=\sum_{U\le P_0}|U|\mu(U,P_0)[P_0/U],
\]
summing over actual subgroups. Its mark at \(K\le P_0\) is
\[
 \sum_{g\in P_0}\ \sum_{g^{-1}Kg\le U\le P_0}\mu(U,P_0)
 = |P_0|\,\triv_{K=P_0}.
\]
Indeed the factor \(|U|\) clears the denominator in counting
fixed cosets by group elements. Split \(Z\) into positive and
negative parts and add a regular orbit to each. This gives two
faithful actions of equal degree \(d\), since the trivial marks
agree, with isomorphic restrictions to every proper subgroup.
Choose labelings by \(d\) letters to obtain the embeddings.

Put \(G=\Sm_d\), \(H_i=\iota_i(P_0)\). The subgroups have
different numbers of common fixed letters. Conjugacy would
preserve those numbers even if it changed the identification of
the two copies of \(P_0\). Thus they are nonconjugate. For any
solvable \(K\le G\) one has
\begin{equation}\label{eq:embeddingmark}
 \mk K(G/H_i)=\frac1{|P_0|}
 \sum_{\varphi:K\incl P_0}
 \#\{g\in G:g^{-1}xg=\iota_i(\varphi(x))\ \forall x\in K\}.
\end{equation}
In fact a \(g\) representing a fixed coset determines exactly
one \(\varphi\), and there are \(|P_0|\) representatives per
coset. The image of each embedding in the sum is proper since
\(K\) is solvable. On this image the two labeled actions are
conjugate by some \(h\in\Sm_d\), say
\(\iota_2(y)=h^{-1}\iota_1(y)h\). Multiplication \(g\mapsto gh\)
matches the two summands. Thus all solvable marks agree, proving
the assertion by Lemma~\ref{lem:table}.
\end{proof}

The proof actually compares the marks at any subgroup having
no embedding onto \(P_0\), since surjectivity of an embedding is
the only obstruction to the argument. An isomorphism of the
integral coset lattices is not needed here. To obtain it together
with the solvable comparison we use Scott's pair instead.

\section{Encoding fixed points in the stabilizers}\label{sec:encode}

Let \(H_1,H_2\) be nonconjugate subgroups of equal order in
a finite group \(G\). Put \(X=G/H_1\). The asymmetry
\begin{equation}\label{eq:asym}
 |X^{H_1}|=[N_G(H_1):H_1]>0,\qquad |X^{H_2}|=0
\end{equation}
is present for every such pair. In the second assertion, inclusion
of \(H_2\) in a conjugate of \(H_1\) would imply equality by
the order assumption. We turn the two numbers into abstract
group invariants.

Choose an odd prime \(\ell\nmid |G|\). Let \(T\) be the
dihedral group of order \(2\ell\), written as \(C_\ell\rtimes C_2\)
with inversion. For a finite group \(J\) define
\[
 \nu_\ell(J)=\#\{R\triangleleft J:|R|=\ell\}.
\]
For an arbitrary \(G\)-set \(B\) put
\[
 L_B=T^B\rtimes G,\qquad J_B(H)=T^B\rtimes H\quad(H\le G),
\]
where \(G\) permutes the coordinates and acts without internal
twists on the factors.

\begin{lem}\label{le:axes}
For every \(H\le G\),
\[
 \nu_\ell(J_B(H))=|B^H|.
\]
Moreover each normal subgroup counted on the left is a coordinate
rotation subgroup on which an element of \(T^B\) acts by inversion.
\end{lem}
\begin{proof}
An order-\(\ell\) subgroup maps trivially to \(H\), then trivially
to the elementary abelian \(2\)-group obtained by quotienting
\(T^B\) by all rotations. It is therefore a line in the elementary
abelian group \(\F_\ell^B\). A reflection in one factor changes
the sign of that coordinate and fixes all others. If a vector
has two nonzero coordinates, changing just one of those signs
cannot give a scalar multiple of the vector, since \(\ell\)
is odd. Thus a line invariant under all reflections must be a
coordinate axis. Each such axis is normal in the base group,
and \(H\) preserves it precisely when its index in \(B\) is
fixed by \(H\). The reflection in that coordinate gives the last
assertion.
\end{proof}

For \(B=X\), abbreviate \(L=L_X\) and \(J_i=J_X(H_i)\).
Equations \eqref{eq:asym} and Lemma~\ref{le:axes} imply
\[
 \nu_\ell(J_1)=[N_G(H_1):H_1],\qquad \nu_\ell(J_2)=0 .
\]
In particular \(J_1,J_2\) are nonisomorphic. On the other hand
\(L/J_i\) is just \(G/H_i\) inflated along \(L\to G\).
Inflation preserves integral equivalence and also solvable
equivalence, because the image of every solvable subgroup is
solvable.

\subsection{Restoring faithfulness}
The base group now acts trivially. We need to keep the subgroups
themselves intact while removing this common kernel. We use
induction and record the preservation statements separately.

\begin{lem}\label{le:ind}
Let \(L\le W\) and let \(B_1,B_2\) be finite \(L\)-sets.
If they are integrally equivalent then the induced \(W\)-sets
are integrally equivalent. If they are solvably equivalent then
the induced \(W\)-sets are solvably equivalent.
\end{lem}
\begin{proof}
Write \(\ind_L^W B=W\times_L B\), the quotient of
\(W\times B\) by \((wg,b)\sim(w,gb)\) for \(g\in L\).
On lattices induction is \(\Z[W]\otimes_{\Z[L]}-\), which
takes isomorphisms to isomorphisms. For \(S'\le W\) solvable,
partition the induced set by projecting to \(W/L\) and taking
preimages of the \(S'\)-orbits there. For a representative
\(w\) of \(S'\orb W/L\), the part over its orbit is induced
to \(S'\) from \(S'\cap wLw^{-1}\). Its fibre over \(wL\)
is \(B\) with action transported from
\(w^{-1}S'w\cap L\). This is a solvable subgroup of \(L\).
The corresponding fibres for \(B_1,B_2\) are isomorphic as
sets with that action. Inducing the isomorphisms and taking the
disjoint union proves the claim. This is the set form of the
Mackey decomposition \cite{Mackey,SerreRep}.
\end{proof}

Take
\[
 W=(L\times L)\rtimes C_2,
\]
where the involution interchanges the two factors. Embed each
\(J_i\) in the first copy of \(L\). Its conjugate under the
involution lies in the second copy, so the intersection of those
two conjugates is trivial. The core is therefore trivial. The
induced set from \(L/J_i\) is \(W/J_i\), and
Lemma~\ref{le:ind} retains the required equivalences.
The abstract stabilizers have not changed.

If \(G\) is metabelian, then \(T^X\) is also metabelian, so
\(L\) has derived length at most four and \(W\) at most five.
Thus starting with Proposition~\ref{pr:diag} gives integrally
equivalent nonisomorphic core-free stabilizers inside a solvable
group. They cannot become conjugate in any overgroup, since
conjugation would give an isomorphism. This answers both parts
of Prasad's Question 1 negatively. Starting with
Proposition~\ref{pr:elementary} gives a negative answer to
Sutherland's Question 4.1 independently of the two external
group-ring and lattice examples. Starting with
Theorem~\ref{th:scott} gives both equivalences simultaneously.

\subsection{Arbitrarily large families}
One can use the same prime \(\ell\) throughout the next step.
An arbitrary order-\(\ell\) subgroup of a direct product of groups
may be diagonal, so a counting assertion for normal subgroups
requires justification.

\begin{lem}\label{le:many}
For nonnegative integers \(u,v\) one has
\[
 \nu_\ell(J_1^u\times J_2^v)=u[N_G(H_1):H_1].
\]
\end{lem}
\begin{proof}
The projection of a normal subgroup of order \(\ell\) to each
factor is normal and either trivial or of order \(\ell\).
No projection to \(J_2\) is nontrivial. A nontrivial projection
to \(J_1\) is a coordinate axis by Lemma~\ref{le:axes}. If
two projections are nontrivial, take a generator and conjugate
by a reflection in the first active factor. This inverts its
first projection and leaves its second unchanged. A power of
the generator with these projections would have exponent
both \(-1\) and \(1\) modulo \(\ell\), which is impossible.
Thus precisely one projection is nontrivial, and every available
axis gives one normal subgroup.
\end{proof}

For \(h=r-1\) take in \(W^h\) the \(r\) subgroups
\[
 J^{(i)}=J_1^i\times J_2^{h-i},\qquad 0\le i\le h .
\]
They have the same index and are core-free, since the core of
a product in a direct product is the product of the cores.
Lemma~\ref{le:many} distinguishes their isomorphism classes.
The coset sets are products of the original coset sets, and
their permutation lattices are the corresponding external
tensor products. Tensor the integral isomorphisms factor by
factor. For solvable equivalence, the projection of any solvable
subgroup of \(W^h\) to each \(W\) is solvable. Take the product
of the equivariant bijections on these projections. It is
equivariant for the given subgroup even when its projections
are not independent. In the solvable ambient case no two
stabilizers can be solvably equivalent, since a bijection for
\(W^h\) itself would make them conjugate.

For the simultaneous case embed \(W^h\) by its regular action
in \(\Sm_t\) for \(t=|W^h|\). Each \(J^{(i)}\) remains
core-free, since an intersection over more conjugating elements
can only shrink. Induction by Lemma~\ref{le:ind} preserves both
equivalences. This proves all the finite-group assertions of
Theorem~\ref{ma:stab}.

\section{Realization by number fields}\label{sec:arithmetic}

We prove a version over an arbitrary number field. For a
finite extension \(F/k\) of number fields, its local algebra
at \(v\) is \(F\otimes_k k_v\), possibly a product of fields.
The stronger comparison used here is an isomorphism of these
algebras at every place. For background on the distinction
between this condition and equality of zeta functions see
\cite{Perlis,Prasad,Suth}.

\begin{lem}\label{le:sym}
Given a number field \(k\), a finite Galois extension \(B/k\)
and \(t\ge3\), there is an \(\Sm_t\)-extension of \(k\) linearly
disjoint from \(B\).
\end{lem}
\begin{proof}
Choose three distinct finite places with residue characteristics
larger than \(t\), unramified in \(B\). At the first prescribe
an irreducible monic reduction of degree \(t\). At the second
prescribe a product of an irreducible of degree \(t-1\) and one
linear factor. Both reductions are separable. At the third
place \(\mathfrak r\) prescribe, modulo \(\mathfrak r^2\),
a polynomial of the form
\[
 (x^2-\pi)\prod_{j=1}^{t-2}(x-u_j),
\]
where \(\pi\in\mathfrak r\setminus\mathfrak r^2\) and the
\(u_j\) have distinct nonzero residues. The Chinese remainder
theorem supplies one monic polynomial over the integers of \(k\)
satisfying all three conditions.

At the third place the simple roots lift over \(k_{\mathfrak r}\)
and the remaining quadratic reduces to \(x^2\). Its constant
coefficient has valuation one because the product of the linear
constant coefficients is a unit. The quadratic is Eisenstein,
hence the local splitting extension is ramified quadratic and
inertia acts as a transposition. At the first two places the
Frobenius permutations have the prescribed cycle types by the
factorization theorem for separable reductions \cite{Neukirch}.
Thus the global group is transitive and contains a
\((t-1)\)-cycle. It is doubly transitive, since the stabilizer
of the remaining point is transitive on all other points.
Conjugating the transposition now gives every transposition,
so the group is \(\Sm_t\).

Let \(K\) be this splitting field. The extension \(K\cap B\)
is Galois over \(k\) and unramified at \(\mathfrak r\).
The normal subgroup fixing the intersection contains a
transposition and hence every transposition. This proves
\(K\cap B=k\) and the claimed disjointness.
\end{proof}

\begin{thm}\label{th:families}
Let \(k\) be any number field and let \(r\ge2\). For either
group in Theorem~\ref{ma:stab} there exist infinitely many
linearly disjoint Galois realizations \(K/k\) such that the
associated fields \(F_1,\ldots,F_r\) have the following
properties.
\begin{enumerate}
\item Every \(F_i\) has Galois closure \(K\) over \(k\), and the
groups \(\gal(K/F_i)\) are pairwise nonisomorphic.
\item The \(F_i\) are pairwise nonisomorphic over \(k\), but all
their local algebras are mutually isomorphic at every place of \(k\).
\item Their integral permutation lattices are mutually isomorphic.
Their finite \'etale classes agree in the six targets
of \eqref{eq:targets}.
\end{enumerate}
\end{thm}
\begin{proof}
Write \(G\) for the ambient group and \(H_i\) for the constructed
subgroups. In the solvable case use the locally cyclic realization
of Shafarevich in the form of Kim and K\"onig
\cite[Theorem 5.1]{KK}, also discussed in the proof of
\cite[Theorem 2.2]{Sonn}. We explain why successive choices
can avoid the compositum of all earlier fields even if one starts
only with existence for each solvable group. Given such a finite
Galois compositum \(B\), realize \(G^m\) locally cyclically with
\(2^m>[B:k]\). The coordinate fields \(K_i'\) are jointly
linearly disjoint, and their subfields \(K_i'\cap B\) also
have product of degrees equal to the degree of their compositum.
If all these intersections were nontrivial that compositum,
inside \(B\), would have degree at least \(2^m\). Thus one
coordinate field is disjoint from \(B\). It still has cyclic
decomposition groups, by projection. In the symmetric case
iterate Lemma~\ref{le:sym} with the compositum of preceding
choices as \(B\).

For each such \(K/k\) put \(F_i=K^{H_i}\). The Galois closure
of \(F_i\) inside \(K\) is the fixed field of the core of
\(H_i\), hence is \(K\). An isomorphism of two \(F_i\) over
\(k\) would extend to the common normal closure and conjugate
their subgroups, impossible because the groups are nonisomorphic.

For any place \(v\) let \(D_v\le G\) be a decomposition group.
In the solvable ambient case the realization ensures it is cyclic.
The isomorphism of integral permutation lattices gives equal
cyclic marks, so all restrictions to \(D_v\) are isomorphic by
Lemma~\ref{lem:table}. In the symmetric case \(D_v\) is solvable
for every realization. At finite places it has the filtration
by wild inertia, inertia and the full decomposition group, with
a group of prime-power order followed by two cyclic factors
\cite[Chapter IV]{Local}. At infinite places its order is at
most two. The simultaneous solvable equivalence therefore gives
the same conclusion. The correspondence for finite \'etale
schemes identifies these restricted sets with the geometric
points of \(F_i\otimes_k k_v\). Finally the integral equivalence
was built into the subgroups, and Corollary~\ref{co:torus}
proves the equality of classes.
\end{proof}

Taking \(k=\Q\) finishes Theorem~\ref{ma:stab}. For instance, one
can impose equality of the local algebras and of the integral
lattices while making the number of possible isomorphism types
of the relative Galois group in a common closure arbitrarily
large. In the solvable construction the local tests pass because
the realization uses only cyclic decomposition groups. In the
symmetric construction every possible decomposition group
passes by solvable equivalence.

\subsection{Boundaries of the results}
There are two different obstructions to extending the comparisons.
First, \eqref{eq:annintro} kills a nonzero finite \'etale
difference in the ordinary ring by a product involving punctured
affine spaces. To see directly that the difference itself is nonzero,
associate to a smooth projective variety the finite Galois set of
its geometric connected components. This gives an additive map
from \(R\) to the group of virtual finite continuous \(\Gamma\)-sets
by Bittner's presentation. Blowing up a smooth center of positive
codimension preserves geometric components of the ambient variety,
and the exceptional projective bundle has the same component set
as the center. The map recovers the original set on finite \'etale
schemes, so separates \(E_V,E_W\). But it sends the affine line
to zero, by subtraction of a point from a projective line. It
therefore cannot decide whether a power of \(\Lef\) alone kills
this difference.

Second, the bad-place theorem used the action of a decomposition
group on a union of orbits. In the transitive setting the
stabilizer construction replaces the action by an induced one
of much larger degree. Induction preserves the positive
comparisons by Lemma~\ref{le:ind}, but does not in general
preserve a specified failure of a restriction test. Consequently
the degree-\(24\) failure of local isomorphism for \'etale
algebras and the realizations of Theorem~\ref{th:families} leave
the corresponding implication for integrally equivalent number
fields undecided.

\end{document}